\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}

\newcommand{\C}[2]{\binom{#1}{#2}}
\title{An independent proof of $z(11,23;3,3)=123$ by column-degree counting}
\author{Hong Xiang\\Independent Researcher\\ORCID 0009-0003-6242-1169}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give an independent proof, by a different method, that the Zarankiewicz
number $z(11,23;3,3)=123$, the maximum number of ones in an $11\times23$
$(0,1)$-matrix with no all-ones $3\times3$ submatrix. This value was first
publicly certified in July 2026 by dfield \cite{dfield}, who reduced a
hypothetical $124$ matrix by deleting a row of degree at most $11$ to the
certified value $z(10,23;3,3)=112$ (DRAT/LRAT and SCIP/VIPR certificates).
Our proof is independent and different: it uses no row deletion, no SAT
certificates and no computer search, but excludes $124$ directly by
column-degree classification and deficit counting. The column degrees of a
hypothetical $124$ matrix fall into six types; the types containing a column
of degree $7$ and the type $6^{11}5^{10}4^{2}$ are excluded by weighted
triple counting, after which any two columns of degree $6$ meet in at most
three rows, and the two remaining types $M_1=6^{9}5^{14}$ and
$M_2=6^{10}5^{12}4^{1}$ are excluded by deficit counting on row triples.
The full derivation is contained in this note. A zero-dependency script in
\texttt{anc/verify\_standalone.py} re-checks the $123$ witness in
\texttt{anc/witness123.json} and the arithmetic tables used below; a Lean~4
project hosted with the accompanying package proves the lower-bound witness
(the upper-bound statement is formalised in Lean but its proof is the
counting argument in this note, not a Lean proof). AI participation is
disclosed: the work was carried out by an AI research agent under the
author's direction.
\end{abstract}

\section{Introduction}
For positive integers $m,n,s,t$, $z(m,n;s,t)$ is the maximum number of ones
in an $m\times n$ $(0,1)$-matrix containing no all-ones $s\times t$
submatrix, equivalently the maximum number of edges in a $K_{s,t}$-free
bipartite graph with parts of sizes $m$ and $n$ \cite{zarankiewicz}.
Neighbouring exact values $z(11,21;3,3)=116$, $z(11,22;3,3)=121$ and
$z(12,22;3,3)=132$ were determined by Bhan, Nobili and Langer \cite{bhan};
for $(11,23)$ the interval $123$--$125$ was known, with a $123$ construction
of Korea Superintelligence Labs and upper bound $125$ from
Davies--Gill--Horsley \cite{dgh}. In July 2026 dfield \cite{dfield} first
publicly certified $z(11,23;3,3)=123$: a $124$-one matrix has a row of
degree at most $\lfloor124/11\rfloor=11$, deleting it leaves at least $113$
ones in $10\times23$, contradicting the certified $z(10,23;3,3)=112$. The
present note is an independent confirmation by a different method---direct
column-degree classification and deficit counting, with no row-deletion
reduction and no DRAT/LRAT certificates---arriving at the same value. We do
not claim priority for the value.

\begin{theorem}
$z(11,23;3,3)=123$.
\end{theorem}

The lower bound is the explicit witness in \texttt{anc/witness123.json}
($123$ ones; all $\C{11}{3}\C{23}{3}=292215$ row/column triples checked,
none all-ones; also proved in Lean by kernel \texttt{decide}). The rest of
this note proves the upper bound: no $124$-one matrix exists.

\section{Set-up and the six degree types}
Suppose an $11\times23$ $(0,1)$-matrix with $124$ ones and no all-ones
$3\times3$ submatrix exists. Identify each column with its support, a subset
of the $11$ rows. For a row triple $T$ let $m_T$ be the number of columns
containing $T$; the hypothesis is $m_T\le2$ for all $T$. With column degrees
$c_j$,
\[
\sum_j c_j=124,\qquad
\sum_j \C{c_j}{3}=\sum_T m_T\le2\C{11}{3}=330. \tag{1}
\]
Put $g(c)=\C{c}{3}-10c+40$. Then $\sum_j\C{c_j}{3}=320+\sum_j g(c_j)$, so
$\sum_j g(c_j)\le10$. Since $g(c)\ge11$ for $c\le3$ (values
$40,30,20,11$) and $g(c)\ge16$ for $c\ge8$, every column degree lies in
$\{4,5,6,7\}$, where $g$ takes values $4,0,0,5$. Writing $n_i$ for the
number of columns of degree $i$, the equations $n_4+n_5+n_6+n_7=23$,
$4n_4+5n_5+6n_6+7n_7=124$ and $4n_4+10n_5+20n_6+35n_7\le330$ have exactly six
solutions:
\[
\begin{array}{c|c|c}
\text{type} & \text{degrees} & \sum\C{c_j}{3}\\\hline
M_1 & 6^{9}5^{14} & 320\\
M_2 & 6^{10}5^{12}4^{1} & 324\\
M_3 & 7^{1}6^{7}5^{15} & 325\\
M_4 & 6^{11}5^{10}4^{2} & 328\\
M_5 & 7^{1}6^{8}5^{13}4^{1} & 329\\
M_6 & 7^{2}6^{5}5^{16} & 330
\end{array}
\]
We exclude $M_3,M_5,M_6$ in \S3, $M_4$ in \S4, and $M_1,M_2$ in \S6, after
the intersection bound of \S5. The \emph{deficit} of a triple is
$d_T=2-m_T\ge0$; the total deficit $\sum_T d_T=330-\sum_j\C{c_j}{3}$ is
$10$ for $M_1$ and $6$ for $M_2$.

\section{Excluding columns of degree $7$}
Fix a column $A$ of degree $7$, with support $R$, $|R|=7$, and complement
$S$, $|S|=4$. For another column $X$ write $a=|X\cap R|$, $b=|X\cap S|$.
Triples inside $R$ are already covered by $A$, so other columns cover each
at most once:
$s_{30}:=\sum_{X\ne A}\C{a}{3}\le\C73=35$.
Triples with one row in $R$ and two in $S$ number $7\C42=42$ and are not
covered by $A$, so $s_{12}:=\sum_{X\ne A}a\C{b}{2}\le84$. Hence
$5s_{30}+3s_{12}\le5\cdot35+3\cdot84=427$. But for a column of degree
$7,6,5,4$ the quantity $5\C{a}{3}+3a\C{b}{2}$ (with $a+b$ the degree,
$a\le7$, $b\le4$) is at least $56,32,14,0$ respectively, by direct
substitution over the finitely many values of $a$. Summing over $X\ne A$:
$M_3$ gives $7\cdot32+15\cdot14=434$, $M_5$ gives
$8\cdot32+13\cdot14=438$, and $M_6$ gives $56+5\cdot32+16\cdot14=440$, all
exceeding $427$. So $M_3,M_5,M_6$ are impossible: there is no column of
degree $7$.

\section{Fixing a column of degree $6$; excluding $M_4$}
Fix a column $A$ of degree $6$, support $R$, $|R|=6$, complement $S$,
$|S|=5$. For another column $X$ write $d=|X\cap R|$, $e=|X\cap S|$. As
above,
\[
s_{30}:=\sum_{X\ne A}\C{d}{3}\le20,\quad
s_{12}:=\sum_{X\ne A}d\C{e}{2}\le120,\quad
s_{03}:=\sum_{X\ne A}\C{e}{3}\le20, \tag{2}
\]
since triples inside $R$ ($20$ of them) are covered once by $A$, triples
with one row in $R$ and two in $S$ ($6\C52=60$) are uncovered by $A$, and
triples inside $S$ ($10$) are uncovered by $A$, each with capacity $2$ in
total. With $\Phi(X)=4\C{d}{3}+2d\C{e}{2}+\C{e}{3}$,
\[
\sum_{X\ne A}\Phi(X)=4s_{30}+2s_{12}+s_{03}\le340. \tag{3}
\]
Direct substitution gives the values of $\Phi$ by degree and $d$:
\[
\begin{array}{c|ccccccc}
\deg\backslash d & 0&1&2&3&4&5&6\\\hline
6 & -&30&28&23&24&40&80\\
5 & 10&16&13&10&16&40&-\\
4 & 4&7&4&4&16&-&-
\end{array}
\]
so $\Phi\ge23,10,4$ for degrees $6,5,4$, with equality only at
$d=3$; $d\in\{0,3\}$; $d\in\{0,2,3\}$ respectively. The minimum possible
left side of (3) is $324$ for $M_1$, $331$ for $M_2$ and $338$ for $M_4$:
slack $16$, $9$ and $2$ respectively.

In particular, in $M_1$ and $M_2$ two columns of degree $6$ meet in at most
$3$ rows: meeting in $d\ge5$ rows gives $\Phi\ge40$, an excess of at least
$17$ over the minimum $23$, exceeding the slack; meeting in exactly $4$
rows is excluded in \S5. Also in $M_2$ a column of degree $6$ meets the
column of degree $4$ in at most $3$ rows, since $d=4$ for the latter gives
$\Phi=16$, excess $12>9$.

Now exclude $M_4$, where the slack in (3) is $2$. For every fixed $A$ of
degree $6$: every column of degree $5$ has $d\in\{0,3\}$ (other values have
excess $\ge3$), every column of degree $4$ has $d\in\{0,2,3\}$, and every
other column of degree $6$ has $d\in\{3,4\}$, with at most two of them
having $d=4$ (excess $1$ each). Let $m$ be the number of columns of degree
$5$ with $d=3$, $x$ the number of other columns of degree $6$ with $d=4$,
and $q$ the number of columns of degree $4$ with $d=3$. From $s_{03}\le20$,
counting only columns of degree $5$ with $d=0$ (each contributing
$\C53=10$) and columns of degree $6$ with $d=3$ (each contributing $1$):
$10(10-m)+(10-x)\le20$, i.e.\ $10m+x\ge90$. From $s_{30}\le20$:
$(10+3x)+m+q\le20$. Hence $m\in\{9,10\}$ and $x=0$: \emph{every two columns
of degree $6$ meet in exactly $3$ rows}. Therefore, with $y_u$ the number
of columns of degree $6$ through row $u$, $\sum_u\C{y_u}{2}=55\cdot3=165$
while $\sum_u y_u=66$; by convexity $\sum_u\C{y_u}{2}\ge165$ with equality
only for $y_u=6$ for all $u$.

If $m=10$ for some (hence every) $A$, each column $B$ of degree $5$ meets
every column of degree $6$ in $3$ rows, so
$\sum_A|A\cap B|=33$; but also
$\sum_A|A\cap B|=\sum_{u\in B}y_u=30$, a contradiction. If $m=9$, each
column of degree $6$ is disjoint from exactly one column of degree $5$;
each column $B$ of degree $5$ meets every column of degree $6$ in $0$ or
$3$ rows and $\sum_A|A\cap B|=30$, so $B$ is disjoint from exactly one
column of degree $6$. Counting disjoint (degree $6$, degree $5$) pairs
gives $11$ from one side and $10$ from the other, a contradiction. Thus
$M_4$ is impossible.

\section{Two columns of degree $6$ meet in at most three rows}
It remains to exclude, in $M_1$ and $M_2$, two columns $A,B$ of degree $6$
meeting in exactly $4$ rows. Write the rows as $I=A\cap B$ ($4$ rows),
$P=A\setminus B$ ($2$), $Q=B\setminus A$ ($2$), $N$ the remaining $3$ rows.
Any other column $X$ contains at most $2$ rows of $I$, since triples inside
$I$ are already covered twice. Classify row triples by their profile
$(i,p,q,n)$ of counts in $I,P,Q,N$, and weight each triple by $w(i,p,q,n)$
from the table (symmetric in $p,q$):
\[
\begin{array}{c|c|c|c}
(i,\{p,q\},n) & w & \text{capacity} & w\cdot\text{capacity}\\\hline
(0,\{0,0\},3)&3&2&6\\
(0,\{0,1\},2)&3&24&72\\
(0,\{0,2\},1)&0&12&0\\
(0,\{1,1\},1)&3&24&72\\
(0,\{1,2\},0)&3&8&24\\
(1,\{0,0\},2)&3&24&72\\
(1,\{0,1\},1)&2&96&192\\
(1,\{0,2\},0)&4&8&32\\
(1,\{1,1\},0)&1&32&32\\
(2,\{0,0\},1)&0&36&0\\
(2,\{0,1\},0)&4&24&96
\end{array}
\]
Here ``capacity'' is the total number of further coverings available to
triples of that profile: the number of such triples times $2$ minus the
coverings already supplied by $A$ and $B$ (a triple is covered by $A$ iff
$q=n=0$, by $B$ iff $p=n=0$). The weighted capacity is
$6+72+0+72+24+72+192+32+32+0+96=598$.
For another column $X$ with profile $(a,p,q,n)$ in $I,P,Q,N$ ($a\le2$), its
weighted triple contribution is
$\sum_{i,p',q',n'}w(i,p',q',n')\C{a}{i}\C{p}{p'}\C{q}{q'}\C{n}{n'}$.
Direct substitution over the finitely many profiles with $a\le2$,
$p,q\le2$, $n\le3$ gives a contribution of at least $44$ if $\deg X=6$, at
least $21$ if $\deg X=5$, and at least $6$ if $\deg X=4$ (the script in
\texttt{anc/} re-checks this arithmetic). Summing over $X\ne A,B$: in $M_1$
there are $7$ further columns of degree $6$ and $14$ of degree $5$, total
at least $7\cdot44+14\cdot21=602>598$; in $M_2$ there are $8$, $12$ and $1$
columns of degrees $6,5,4$, total at least
$8\cdot44+12\cdot21+6=610>598$. Both contradict the weighted capacity.
Hence in $M_1$ and $M_2$ any two columns of degree $6$ meet in at most
$3$ rows.

\section{Deficit counting: excluding $M_2$ and $M_1$}
For a row $u$ let $y_u$ be the number of columns of degree $6$ through $u$,
$f_u$ the number of columns of degree $5$ through $u$, and (in $M_2$)
$t_u\in\{0,1\}$ indicate whether $u$ lies in the column of degree $4$. Let
$D_u=\sum_{T\ni u}d_T$ be the deficit of triples through $u$, and for rows
$u\ne v$ let $D_{uv}=\sum_{w}d_{uvw}$, $s_{uv}$ the number of columns of
degree $6$ through both $u,v$, $p_{uv}$ the number of columns of degree
$5$ through both, and $q_{uv}$ (in $M_2$) indicate that both lie in the
column of degree $4$. Counting coverings of triples through $u$, resp.\
through $u,v$,
\[
D_u=90-10y_u-6f_u-3t_u,\qquad
D_{uv}=18-4s_{uv}-3p_{uv}-2q_{uv}, \tag{4}
\]
(with $t_u=q_{uv}=0$ in $M_1$), since a column of degree $c$ through $u$
covers $\C{c-1}{2}$ triples through $u$ and a column of degree $c$ through
$u,v$ covers $c-2$ triples through $u,v$, against capacities
$2\C{10}{2}=90$ and $2\cdot9=18$. Moreover $D_{uv}\le\min(D_u,D_v)$,
$\sum_v D_{uv}=2D_u$, $\sum_v s_{uv}=5y_u$, $\sum_v p_{uv}=4f_u$, and
$D_u$ is at most the total deficit.

\subsection*{Excluding $M_2$}
Here $\sum_u y_u=60$ and $\sum_u\C{y_u}{2}=\sum_{A}|A\cap B|$ over pairs of
columns of degree $6$ is at most $45\cdot3=135$ by \S5. By convexity
$\sum_u\C{y_u}{2}\ge135$ given $\sum y_u=60$, with equality only for five
rows with $y_u=6$ and six rows with $y_u=5$; hence every two columns of
degree $6$ meet in exactly $3$ rows. The total deficit is $6$, so
$D_u\le6$. If $y_u=6$ then $D_u=30-6f_u-3t_u$, so $f_u\le5$, and $f_u=5$
forces $t_u=0$, $D_u=0$. If $y_u=5$ then $D_u=40-6f_u-3t_u\le6$ forces
$f_u=6$ (for $f_u\le5$ gives $D_u\ge7$, and $f_u\ge7$ gives $D_u<0$).
Since $\sum_u f_u=60$ and the six rows with $y_u=5$ contribute $36$, the
five rows with $y_u=6$ have $f$-values $5,5,5,5,4$; the four rows with
$y_u=6$, $f_u=5$ have $D_u=0$ and lie outside the column of degree $4$,
whose support $F$ therefore contains at most one row with $y_u=6$ and at
least three rows with $y_u=5$. Pick $a\in F$ with $y_a=5$; then $f_a=6$ and
$D_a=40-36-3=1$.

For each of the four rows $u$ with $D_u=0$ and $u\notin F$, (4) gives
$4s_{uv}+3p_{uv}=18$ for every $v$, so $(s_{uv},p_{uv})\in\{(3,2),(0,6)\}$;
since $\sum_v s_{uv}=5y_u=30$ over the ten values of $v$, in fact
$s_{uv}=3$ and $p_{uv}=2$ for all $v$, in particular for $v=a$.

Now count $\sum_{v\ne a}\C{s_{av}}{2}$ in two ways. It equals the number of
pairs of columns of degree $6$ through $a$ times their common rows other
than $a$: there are $\C52=10$ such pairs, each meeting in exactly $3$ rows,
one of them $a$, giving $10\cdot2=20$. The four rows $u$ above contribute
$\C32=3$ each, total $12$. The remaining six rows $v$ satisfy
$\sum s_{av}=5y_a-12=13$ and $\sum\C{s_{av}}{2}=8$, forcing the multiset
$\{3,2,2,2,2,2\}$ (the minimum of $\sum\C{s}{2}$ given sum $13$ over six
values is $8$, attained only there). Also $\sum p_{av}=4f_a=24$, of which
the four rows $u$ contribute $8$, leaving $\sum p_{av}=16$ over the
remaining six rows, three of which lie in $F$ ($q_{av}=1$) and three
outside. But $\sum_v D_{av}=2D_a=2$ with $D_{av}\ge0$, so $D_{av}\le2$ for
all $v$. For a remaining row with $s_{av}=2$: if $q_{av}=1$ then
$D_{av}=8-3p_{av}\ge0$ gives $p_{av}\le2$; if $q_{av}=0$ then
$D_{av}=10-3p_{av}\in[0,2]$ gives $p_{av}=3$. For the row with $s_{av}=3$:
if $q_{av}=1$, $D_{av}=4-3p_{av}\in[0,2]$ gives $p_{av}=1$; if $q_{av}=0$,
$D_{av}=6-3p_{av}\in[0,2]$ gives $p_{av}=2$. In either case
$\sum p_{av}\le14$ over the remaining six rows ($1+2+2$ inside $F$ and
$3+3+3$ outside, or $2+2+2$ inside and $2+3+3$ outside), contradicting
$\sum p_{av}=16$. Thus $M_2$ is impossible.

\subsection*{Excluding $M_1$}
Here $\sum_u y_u=54$, $\sum_u f_u=70$, total deficit $10$, and
$\sum_u\C{y_u}{2}\le36\cdot3=108$ by \S5. Also $D_u=90-10y_u-6f_u$ satisfies
$0\le D_u\le10$; in particular $y_u=6$ forces $f_u\le5$, $y_u=5$ forces
$f_u\le6$, and $y_u=4$ forces $f_u\in\{7,8\}$. Moreover
$\sum_u(y_u-5)^2=\sum y_u^2-10\sum y_u+275\le(2\cdot108+54)-540+275=5$.
Hence no $y_u$ is at most $2$ or at least $8$; $y_u=7$ would leave ten rows
with $y$-sum $47$, i.e.\ total deviation $-3$ from $5$, but squared
deviations totalling at most $1$, impossible for integers; and $y_u=3$
would force the distribution $3,5^{9},6$ (remaining deviation sum $+1$,
squared deviations at most $1$). In that distribution
$\sum f_u\le10+9\cdot6+5=69<70$, since $y_u=3$ gives $6f_u\le60$ from
$D_u\ge0$. So this distribution is also impossible.

Hence $y_u\in\{4,5,6\}$ for all $u$. Let $n_i$ count rows with $y_u=i$.
From $\sum y_u=54$ and $n_4+n_5+n_6=11$, $n_4=n_6+1$ and $n_5=10-2n_6$.
Since $f_u\le8,6,5$ for $y_u=4,5,6$ respectively,
$70=\sum f_u\le8n_4+6n_5+5n_6=68+n_6$, so $n_6\ge2$. Also
$\sum\C{y_u}{2}=6n_4+10n_5+15n_6=106+n_6\le108$, so $n_6\le2$. Thus
$n_6=2$, $n_4=3$, $n_5=6$, every two columns of degree $6$ meet in exactly
$3$ rows, and equality holds throughout: rows with $y=4,5,6$ have
$f=8,6,5$ and $D=2,4,0$ respectively.

Take a row $u$ with $y_u=6$, so $D_u=0$. As in $M_2$,
$(s_{uv},p_{uv})\in\{(3,2),(0,6)\}$ for all $v$ and $\sum_v s_{uv}=30$
forces $s_{uv}=3$, $p_{uv}=2$ for all $v$. Now take a row $a$ with
$y_a=4$, so $f_a=8$, $D_a=2$. Counting $\sum_{v\ne a}\C{s_{av}}{2}$ as
before: pairs of columns of degree $6$ through $a$ number $\C42=6$, each
contributing $2$ common rows other than $a$, total $12$. The two rows $u$
with $y_u=6$ have $s_{au}=3$, contributing $\C32=3$ each. The remaining
eight rows satisfy $\sum s_{av}=5y_a-6=14$ and $\sum\C{s_{av}}{2}=6$,
forcing six values $2$ and two values $1$ (the minimum of
$\sum\C{s}{2}$ given sum $14$ over eight values). Also
$\sum p_{av}=4f_a=32$, of which the two rows $u$ contribute $4$, leaving
$\sum p_{av}=28$ over the remaining eight rows. But $D_{av}\ge0$ gives
$4s_{av}+3p_{av}\le18$: rows with $s_{av}=2$ have $p_{av}\le3$ and rows
with $s_{av}=1$ have $p_{av}\le4$, so $\sum p_{av}\le6\cdot3+2\cdot4=26<28$,
a contradiction. Thus $M_1$ is impossible.

All six types are excluded, so no $124$-one matrix exists and
$z(11,23;3,3)=123$. \qed

\section*{Ancillary files}
\texttt{anc/witness123.json} contains the $123$ witness.
\texttt{anc/verify\_standalone.py} is a zero-dependency script re-checking
the witness (all $292215$ row/column triples) and the arithmetic tables of
\S\S2--5 (degree-type enumeration, the $\Phi$ table, and the weighted
profile minima $44/21/6$ with capacity $598$). It does not replace the
counting argument above.

\end{document}